\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,left=2.75cm,right=2.75cm,top=2.7cm,bottom=2.7cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array,booktabs,enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usepackage{tikz-cd}
\usetikzlibrary{arrows.meta,positioning,decorations.pathreplacing,calc}
\definecolor{linkblue}{RGB}{0,103,148}
\definecolor{accblue}{RGB}{40,95,125}
\definecolor{accamber}{RGB}{161,107,36}
\definecolor{paleblue}{RGB}{232,241,246}
\definecolor{paleamber}{RGB}{248,240,228}
\usepackage[colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue]{hyperref}
\hypersetup{pdftitle={Smoothability in length eight and the limits of Specht multiplicity tests},pdfauthor={Eren Ercan}}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\PP}{\mathbb P}

\newcommand{\bw}{\mathop{\textstyle\bigwedge}\nolimits}

\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\sgn}{sgn}

\DeclareMathOperator{\rk}{rank}

\begin{document}
\title[Smoothability in length eight]{Smoothability in length eight and the limits of Specht multiplicity tests}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{25 December 2026}
\newcommand{\G}{\mathcal G}
\newcommand{\pf}{\operatorname{Pf}}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\tens}{\otimes}
\newcommand{\GL}{\mathrm{GL}}
\begin{abstract}
An eight-dimensional commutative algebra over an algebraically closed field of characteristic zero is smoothable if and only if the Specht module of shape $(3,3,2)$ occurs at most $42$ times in its alternating quotient. Every nonsmoothable algebra has multiplicity $48$. A second criterion, independent of the polynomial calculation, uses the symmetric square of the canonical module. For Hilbert function $(1,4,3)$ the multiplicity is at most $36$ on the Salmon--Turnbull divisor, with equality generically. At a transverse base point of the net of quadrics we compute the multiplicity on every rank stratum and determine the local Pfaffian ideals along the smooth part of the divisor. The same Schur projection of the determinant gives equations for minimal border rank on the binding locus of $8\times8\times8$ tensors, together with the commutation equations. In every sufficiently large format we construct local Gorenstein algebras whose multiplication tensors have quadratic border rank although they satisfy all determinant Schur rank inequalities for minimal border rank.
\end{abstract}
\maketitle

\section{The multiplicity criterion}
Let $A$ be a commutative unital algebra of dimension $n$ over an algebraically closed field $k$ of characteristic zero. Define
\[
 \beta_A(a,b)=a_1b_1\wedge\cdots\wedge a_nb_n,\qquad
 \G(A)=A^{\tens n}/\rad\beta_A
\]
on pure tensors and extend by bilinearity. The target is $\det A$ with the sign action of $S_n$. The radical is an ideal. Write $m_\lambda(A)=[\G(A):S^\lambda]$ and $f^\lambda=\dim S^\lambda$. An algebra is smoothable if its law is in the closure of the orbit of the split algebra $k^n$.

\begin{maintheorem}\label{th:main}
For $n\le8$, the algebra $A$ is smoothable if and only if $\G(A)$ embeds as an $S_n$-module in $k[S_n]$. In length eight the following single test suffices:
\[
 A\text{ is smoothable}\quad\Longleftrightarrow\quad
 m_{(3,3,2)}(A)\le42.
\]
Every nonsmoothable algebra of length eight has $m_{(3,3,2)}(A)=48$.
\end{maintheorem}

An inequality in one direction holds in every length. On the split algebra the idempotent tensors surviving in $\G$ are the orderings of all $n$ primitive idempotents. Along a smoothing, the ranks of the multiplicity pairings can only fall, since the group idempotents split the tensor powers into direct summands. Thus $m_\lambda\le f^\lambda$ on the smoothable locus.

Cartwright, Erman, Velasco and Viray \cite[Theorems 1.1 and 1.3]{CEVV} describe the first other component of the Hilbert scheme of points. In lengths at most eight every nonsmoothable algebra has length eight and is local with Hilbert function $(1,4,3)$. Choosing lifts of the cotangent space gives
\[
 A=k\oplus V\oplus W,\qquad \dim V=4,\quad\dim W=3,\quad
 VW=W^2=0,\qquad Q:\Sym^2 V\twoheadrightarrow W.
\]
The three coordinate forms $Q_i$ on $V$ span a net of quadrics. Put
\begin{equation}\label{eq:kappa}
 \kappa=\begin{pmatrix}0&Q_3&-Q_2\\-Q_3&0&Q_1\\Q_2&-Q_1&0\end{pmatrix},
 \qquad P=\pf(\kappa).
\end{equation}
Their theorem identifies the smoothable locus of these nets with the irreducible reduced divisor $P=0$. One can work in four variables by lifting a basis of $V$. A smoothing of the abstract algebra lifts the generators on a neighborhood by Nakayama's lemma. Conversely an embedded smoothing gives a smoothing of the algebra.

The alternating quotient gives another test on this component. Write $m=m_{(3,3,2)}$. A base point $[e]\in\PP(V)$ satisfies $Q(e,e)=0$. Call it transverse if $Q(e,-)$ has rank three.
\begin{maintheorem}\label{th:net}
For every surjection $Q$ as above,
\[
 P\ne0\ \Longrightarrow\ m=48,\qquad P=0\ \Longrightarrow\ m\le36.
\]
If the net has a transverse base point, then $m=6\rk\kappa-24$.
\end{maintheorem}

\begin{center}
\begin{tabular}{@{}lcl@{}}
\toprule
Condition & $m$ & Proof\\
\midrule
Transverse point, $\rk\kappa=6,8,10,12$ & $12,24,36,48$ & Sections \ref{sec:cross} and \ref{sec:up}\\
Arbitrary base locus, $P=0$ & $\le36$ & Section \ref{sec:up}\\
No transverse point, $P\ne0$ & $48$ & Section \ref{sec:multiple}\\
Two labels in length eight & $m_{(6,2)}\le20$ iff smoothable & Section~\ref{sec:canonical}\\
All Schur tests in large format & $\Theta(N^2)$ border rank possible & Section~\ref{sec:large}\\
Binding tensors in format eight & cutoff $42$ & Section \ref{sec:tensor}\\
\bottomrule
\end{tabular}
\end{center}

The earlier calculation \cite{AQ} found the block, its universal upper bound and a pencil with ranks $36$ and $48$. A pencil leaves open whether the rank can fall below $48$ away from the divisor. We prove the lower bound first by finding three copies of a six-dimensional alternating form in the block. When all the base points are multiple, we compute the derivative on a radical. Both arguments use finite polynomial identities. Section~\ref{sec:check} describes their verification and the accompanying code. Section~\ref{sec:canonical} gives a second criterion using only two labels. The large-format result uses the marked exterior powers from the same construction. Theorem~\ref{th:main} follows from Theorem~\ref{th:net}, the classification above and $f^{(3,3,2)}=42$.

\section{A computation-free test using the canonical module}\label{sec:canonical}
Let $\omega_A=A^\vee$ with its usual $A$-action. For all $n\ge4$ we have
\begin{equation}\label{eq:square}
 m_{(n-2,2)}-f^{(n-2,2)}= n-\dim_k\Sym_A^2\omega_A .
\end{equation}
Here is a proof using the two-label construction of \cite{AQ}. The invariants under permutations of the last $n-2$ slots are generated by the first two slots. Indeed a sum of insertions of $a$ over all slots acts on the determinant as the scalar $\Tr(m_a)$, hence as that scalar on $\G$. In any symmetric set of slots the sums of single insertions generate all symmetric tensors, by expanding products and subtracting terms with coincident slots. Average a lift, then move the sums to the first two slots.

A tensor $w\in A\otimes A$ maps to zero exactly when $(a\otimes b)w$ is symmetric for all $a,b$. This follows by wedging against all remaining entries. Equivalently $w$ is symmetric and $(a\otimes1)w=(1\otimes a)w$ for all $a$. These tensors are dual to $\Sym_A^2\omega_A$. Taking symmetry also in the first two slots leaves dimension $\binom{n+1}2-\dim\Sym_A^2\omega_A$. Pieri gives the three shapes $(n),(n-1,1),(n-2,2)$, each once in the corresponding permutation module. The first two multiplicities are $1,n-1$ by the same trace argument on zero or one distinguished slots. Subtraction gives \eqref{eq:square}.

\begin{proposition}\label{pr:canonical}
In length eight an algebra is smoothable if and only if $\dim\Sym_A^2\omega_A\ge8$, equivalently $m_{(6,2)}\le20$. Every nonsmoothable algebra has $\dim\Sym_A^2\omega_A=6$ and $m_{(6,2)}=22$.
\end{proposition}
\begin{proof}
Necessity follows by smoothing. In the nonsmoothable case \cite{CEVV} gives Hilbert function $(1,4,3)$ and $\kappa$ invertible. In a symmetric balanced tensor, multiplication by each $w\in W$ first forces all terms involving the unit to vanish: a fixed vector proportional to every $w$ must be zero. The $\Sym^2V$ part must have all columns in the common radical of the three quadrics by comparing the $W\otimes V$ and $V\otimes W$ parts of the balance equations. This radical is zero since $\kappa$ is invertible. A cross term $\sum_i(v_i\otimes w_i+w_i\otimes v_i)$ is balanced precisely when $Q_i v_j=Q_j v_i$ for each pair, or $(v_i)\in\ker\kappa$. Thus only $\Sym^2 W$ remains, of dimension six. Apply \eqref{eq:square}.
\end{proof}

The defect $n-\dim\Sym^2_A\omega_A$ adds under products, by splitting the canonical module with the orthogonal idempotents. Every Gorenstein factor has defect zero. In particular adjoining any number of reduced points to a nonsmoothable length-eight algebra still gives an excess of two in shape $(n-2,2)$. The other shape in Theorem~\ref{th:main} distinguishes the two strata of nets by a gap of twelve and records their contact with the divisor.

\section{A skew matrix of order sixty}\label{sec:block}
We recall the construction of \cite{AQ} to fix the constants. Give $V,W$ degrees $1,2$. A tensor of degree $d$ has at least $8-d$ unit slots, so branching forces $d\ge5$ for shape $(3,3,2)$. The shape is self-conjugate and the determinant degree is ten. The induced pairing on $\G$ is perfect, so only degree five contributes. There are three unit slots and five entries of $V$. Pieri's rule gives the multiplicity space $\mathbb S_{(3,2)}V$, of dimension $60$.

Number the slots by rows of the tableau $T=(012,345,67)$. Write $y_T=c_Tr_T$ for column alternation after row symmetrization. For a semistandard word $t=(a,b,c;d,e)$ of shape $(3,2)$ on four letters, let $m_t$ place its letters in slots $(3,4,5,6,7)$ and $n_t$ in $(1,4,7,2,5)$, filling the other slots with units. In lexicographic order put
\[
 B_{s,t}=\beta_A(m_s,y_{T^t}n_t).
\]
We trivialize the determinant in the order $1,V,W$. The adjoint of $g\in S_8$ is $\sgn(g)g^{-1}$, so $y_T^\dagger=y_{T^t}$. Hence $\beta_A(y_Tm_s,y_{T^t}n_t)=960B_{s,t}$ by the hook product. The two sets are semistandard bases for the images of the primitive idempotents, and $m=\rk B$. Transposing the slots interchanges the two lists by an odd involution, giving $B^t=-B$. Every surviving term has one unit, four distinct single letters and three products. Its value is a signed three-column minor of $Q$.

\begin{lemma}[\cite{AQ}]\label{lem:upper}
For every $Q$ we have $\rk B\le48$.
\end{lemma}
\begin{proof}
A general pair of quadrics is simultaneously diagonalizable with distinct eigenvalues. Changing the pencil by a fractional linear transformation and rescaling coordinates gives $Q_1=I$, $Q_2=\operatorname{diag}(0,1,2,a)$ with $Q_3$ arbitrary. The polynomial matrix $U$ of \cite{AQ} has size $60\times12$ and satisfies $BU=0$ in the eleven parameters. The checker verifies all coefficients and a minor equal to $15085$ modulo $32003$ at $a=3$ and upper triangle $(1,\ldots,10)$ in lexicographic order for $Q_3$. Thus the rank bound holds on a dense set. All larger minors vanish identically.
\end{proof}

\section{The lower bound at a transverse point}\label{sec:cross}
Choose $V=ke\oplus W$ using $Q(e,-)$ to identify the complement with $W$. Then
\[
 Q(e,e)=0,\qquad Q(e,u)=u,\qquad Q(u,v)=z(u,v),\quad u,v\in W.
\]
The form $\kappa$ on $W\tens V$ evaluates on $a\tens u,b\tens v$ as
$\det(a,b,Q(u,v))$. The isotropic space $W\tens e$ pairs perfectly with the alternating tensors in $W\tens W$. Its orthogonal quotient is $\Sym^2 W$, where the induced skew form will be denoted by $K$. Thus
\begin{equation}\label{eq:reduce}
 \rk\kappa=6+\rk K,\qquad P=\text{a nonzero constant times }\pf K.
\end{equation}
Use the basis $11,12,13,22,23,33$ of symmetric matrices, with both off-diagonal entries one for a mixed pair. The map $z\mapsto K$ has rank $15$ by the formula above (also checked in Section~\ref{sec:check}). The three maps $z(u,v)=l(u)v+l(v)u$ for a basis of $W^*$ span its kernel. They change the lifts of $W$ by multiples of $e$, so the rank of $B$ depends only on $K$. A change of basis in $W$ acts on this form by congruence on symmetric tensors and a determinant factor.

Group the words by their number of occurrences of the first letter $e$, in decreasing order. The group sizes are $6,18,21,15$. The first $24$ words give an isotropic space. Indeed at most four letters $e$ can occur, one single and at most one per product. With four occurrences the entry is independent of $z$ and the corresponding block at $z=0$ vanishes by the tableau formula. The matrix between the first and last groups of $24$ and $36$ words is
\[
 R=\begin{pmatrix} R_0&X\\ Y&Z\end{pmatrix},\qquad
 \deg (R_0,X,Y,Z)=(0,1,1,2).
\]
Here $R_0$ has size $6\times21$ and rank six. Let $E$ be the matrix of the usual free-variable basis of $\ker R_0$ in reduced row echelon form and put
$J=R_0^t(R_0R_0^t)^{-1}$. These rational matrices are defined over $\Q$. Eliminating the six pivots leaves the matrix $[YE,\ Z-YJX]$.

\begin{lemma}\label{lem:trace}
Let $L$ have diagonal $(1,2,2,1,2,1)$ repeated three times. There are a constant matrix $A_0$ and a matrix $D(z)$ of linear forms, each of size $18\times15$, for which
\begin{equation}\label{eq:factor}
 L[YE,\ Z-YJX]=(I_3\tens K)[A_0,\ D(z)].
\end{equation}
On triples of symmetric matrices write $C(B_1,B_2,B_3)=\sum_i B_i e_i^*$, using the coordinate covectors of $W$. Then $\operatorname{im}A_0=\ker C$. The columns of $CD$ are $864$ times the normalized row polarizations at the fifteen semistandard words on $W$ of
\begin{equation}\label{eq:F}
 F(u,v)=uK(u^2,v^2)-vK(u^2,u\tens v+v\tens u).
\end{equation}
They span all values of $F$.
\end{lemma}
\begin{proof}
Here are the coefficient calculations, specified also in \texttt{factor()} in the ancillary file. Denote the left two matrices of \eqref{eq:factor} by $M(z),N(z)$ and put $K_z=I_3\tens K(z)$. Choose $h$ lifting twice the direct sum of three standard skew forms of order two, by setting free coordinates to zero. Define
\[
 A_0=K_h^{-1}M(h),\quad D_h=K_h^{-1}N(h),\quad
 D_i=K_h^{-1}\bigl(N(h+u_i)-N(h)-N(u_i)-K_{u_i}D_h\bigr)
\]
for the $18$ coordinate vectors $u_i$ of $z$. Set $D(z)=\sum z_iD_i$. Substitution gives $M(u_i)=K_{u_i}A_0$, $N(u_i)=K_{u_i}D_i$ and
\[
 N(u_i+u_j)=(K_{u_i}+K_{u_j})(D_i+D_j)\quad(i<j).
\]
These are all coefficients by homogeneity. Row reduction gives $\rk A_0=15$ and $CA_0=0$. For the last identity let $a\odot b=(a\tens b+b\tens a)/2$. For each word, sum
\[
 72\left[a K(b\odot c,d\odot e')-2d K(a\odot b,c\odot e')\right]
\]
over all $3!2!$ permutations within its rows $(a,b,c;d,e')$, including repetitions. At each $u_i$ the result is the corresponding column of $CD_i$. Stacking the $18$ matrices vertically gives rank $15$, unchanged when adjoining all $60$ weakly row-increasing words. Thus the spanning assertion holds with coefficients independent of $z$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[paleblue](0,0)rectangle(3.8,1.65);
\fill[paleamber](3.8,0)rectangle(4.7,1.65);
\draw[accblue] (0,0)rectangle(4.7,1.65);
\draw[accblue](3.8,0)--(3.8,1.65);
\node at (1.9,1.09){$\operatorname{im}A_0=\ker C$};
\node at (1.9,.52){$15$ dimensions};
\node at (4.25,.85){$3$};
\draw[->,thick,accamber](4.25,-.75)--(4.25,-.04);
\node[anchor=east] at (4.12,-.5){$CD$ from $F(u,v)$};
\draw[->,thick,accblue](4.9,.83)--node[above]{$I_3\otimes K$}(7.15,.83);
\foreach \i in {0,1,2}{
\filldraw[fill=paleblue,draw=accblue](7.4,\i*.59)rectangle(10.85,\i*.59+.47);
\node at (9.12,\i*.59+.23){$\operatorname{im}K$};}
\node at (9.12,-.5){$3\,\rk K$ dimensions};
\end{tikzpicture}
\caption{After six pivots, the first fifteen columns miss only the trace. Any covector that still detects a missing direction after the second map would force contradictory bounds on $\dim\ker K$.}
\label{fig:trace}
\end{figure}

\begin{proposition}\label{pr:lower}
The matrix $R$ has rank $6+3\rk K$. Consequently $m\ge12+6\rk K$.
\end{proposition}
\begin{proof}
It suffices that $\operatorname{im}[A_0,D]+(\ker K)^3$ be the full space of triples. Any covector annihilating this sum has the form $xC$ with $x\in W^*$. Suppose $x\ne0$. For $v\in\ker x$ and $x(u)\ne0$, applying $x$ to \eqref{eq:F} gives $K(u^2,v^2)=0$. Squares span symmetric tensors, so $\Sym^2(\ker x)\subset\ker K$. Hence $\dim\ker K\ge3$ and by parity at least four. On the other hand $xC$ kills $(\ker K)^3$, so every symmetric matrix in $\ker K$ kills $x$. This puts $\ker K$ inside the three-dimensional space $\Sym^2(\ker x)$, a contradiction. The rank follows from \eqref{eq:factor}. An isotropic subspace pairing across a block of rank $a$ gives rank at least $2a$ by taking an invertible cross minor.
\end{proof}

\section{The upper bounds and orders of vanishing}\label{sec:up}
For $\rk K=6$ the lower bound equals Lemma~\ref{lem:upper}. For $\rk K=4$ the kernel is a pencil of ternary quadrics. A general pencil is diagonalizable with distinct generalized eigenvalues. All three coefficients of the one relation among its diagonal coordinates are then nonzero. Rescaling the three coordinates makes the kernel the traceless diagonal plane. Write $T_0$ for the matrix with columns
\[
 (1,0,0,1,0,1)^t,\qquad e_2,\quad e_3,\quad e_5
\]
in the six symmetric coordinates. We need only consider $K=2T_0 M T_0^t$ for $M$ skew of order four with independent upper entries $b,c,d,e',f,g$ in lexicographic order. A lift of $K$ has rows
\[
 z=\begin{pmatrix}
 2(e'-d)&2c&-b-g&2d&0&-2d\\
 -2c&-2d&0&2(c-f)&b-g&2c\\
 2b&0&0&-2b&0&0
 \end{pmatrix}.
\]
Fraction-free elimination on $B/36$ gives eighteen skew pivots and zero residual matrix over $\Q[b,c,d,e',f,g]$ (Section~\ref{sec:check}). The rank-four stratum of skew forms is irreducible. By density this gives the bound $36$ throughout it.

For rank two apply the same diagonalization to the support plane in the dual symmetric space. One representative up to scale is the exterior product of the functionals with coordinates $(1,0,0,-1,0,0)$ and $(0,0,0,1,0,-1)$. Its lift gives rank $24$ by integer elimination. Scalar changes of $K$ are allowed by scaling the complement of $e$ and renormalizing $Q(e,-)$. Density again gives the bound everywhere in this stratum. For $K=0$ the lift $z=0$ gives rank $12$. Proposition~\ref{pr:lower} attains each bound.

The incidence of a transverse zero projects openly to the space of nets. Indeed the derivative of its three defining equations in the three projective coordinates is invertible, so the projection is étale there. This open set meets the divisor by the preceding rank-four example. Irreducibility of $P=0$ now gives $m\le36$ on the whole divisor and equality generically.

\begin{corollary}\label{cor:ideals}
Let $I_{2j}$ be the ideal of the size $2j$ Pfaffians of $B$ on the space of ordered independent triples. For $19\le j\le24$,
\[
 I_{2j}\subseteq(P^{j-18}).
\]
At every net with a transverse base point and $\rk\kappa=10$ there is equality in the local ring. In particular on a discrete valuation arc through such a net, with $P$ generically nonzero, the Smith entries of $B$ are $36$ units, $12$ associates of $P$ and $12$ zeros.
\end{corollary}
\begin{proof}
At the generic point of the divisor split off $18$ unit skew pairs. The residual matrix has entries divisible by $P$, proving the divisibility there and hence globally by primality. At a point as stated we may choose the moving transverse zero étale locally. Here $[A_0,D]$ is onto, since $xF=0$ for nonzero $x$ would imply $\dim\ker K\ge4$. Thus a maximal cross minor is a unit times $(\det K)^3$, by \eqref{eq:factor} and the six pivots. The Pfaffian on those $48$ indices is that minor up to sign, by isotropy. It is a unit times $P^6$. After splitting $18$ pairs, the residual matrix is divisible by $P$ since it vanishes on the reduced divisor. Dividing it by $P$ gives rank at least twelve in the residue field by the Pfaffian just found. Its generic rank is twelve by Lemma~\ref{lem:upper} and Proposition~\ref{pr:lower}. Splitting six more pairs therefore exhausts it. This proves the ideal equalities by faithful flatness and gives the assertion on arcs.
\end{proof}

\section{Multiple base points}\label{sec:multiple}
Every net has a projective base point by the height bound for an ideal generated by three quadrics. If $\rk Q(e,-)\le1$, take a nonzero $a\in W$ spanning a line containing the image. Then $a\tens e$ lies in the radical of $\kappa$. Thus for $P\ne0$ it remains to handle a point of rank two.

Choose coordinates $e,x,y,z$ on the source (we now use $z$ for the fourth basis vector) so the only nonzero entries involving $e$ in the three symmetric matrices are $Q_1(e,x)=Q_2(e,y)=1$ and their transposes. Call the ternary restrictions $F,G,H$. Here $H\ne0$ by independence. The rank of $H$ and the position of the line $kz$ determine its form up to changes preserving this line and rescaling. Indeed, for a nonisotropic vector split off its orthogonal complement, for an isotropic nonradical vector complete it to a hyperbolic pair, and for a radical vector diagonalize on the quotient. A change of the other two coordinates is absorbed by a change of the first two forms. This gives the seven rows in Table~\ref{tab:mult}. Entries denote symmetric bilinear forms.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccr@{}}
\toprule
$H$ in order $xx,xy,xz,yy,yz,zz$ & $P$ & $\rk B_0$ & $\rk D_0$\\
\midrule
$(1,0,0,1,0,1)$ & $-F_{yz}+G_{xz}$ &36&12\\
$(1,0,0,0,0,1)$ & $-F_{yz}$ &36&12\\
$(0,0,1,1,0,0)$ & $F_{yz}-G_{zz}$ &36&12\\
$(0,0,1,0,0,0)$ & $F_{yz}$ &36&12\\
$(1,0,0,1,0,0)$ & $0$ &24&\\
$(1,0,0,0,0,0)$ & $0$ &20&\\
$(0,0,0,0,0,1)$ & $0$ &24&\\
\bottomrule
\end{tabular}
\caption{The seven possible positions of the kernel line. In the first four cases the first variation on the radical is $P D_0$.}\label{tab:mult}
\end{table}

Replace $(F,G)$ by $(tF,tG)$, and write $B(t)=B_0+tB_1+t^2B_2$. For every $t\ne0$ the rank is unchanged, by scaling $e$ by $t^{-1}$ and the first two forms by $t$. The Pfaffian is linear in $(F,G)$: every term uses each form twice by counting the edges between the three groups of four indices in \eqref{eq:kappa}, and the three $e$ indices use three of the four occurrences of the first two forms.

For each of the first four rows, let $N$ be a basis matrix of $\ker B_0$. The calculation gives
\[
 N^t B_1 N=P(F,G,H)D_0,\qquad \rk D_0=12.
\]
For reproducibility, set each of the twelve entries of $(F,G)$ to one in turn, with all others zero. Since one of the two ternary forms is zero, $B_2=0$ in each test. Subtract $B_0$ and restrict to its kernel. If $p_i$ denotes the coefficient in the table and $D_i$ the resulting restriction, the twelve tests give $p_jD_i=p_iD_j$ with $j$ the first index with $p_j\ne0$, and $\rk D_j=12$. These are all the linear coefficients.

Over $k[[t]]$ split off a nonsingular principal block of size $36$ at zero. The remaining block has first coefficient the indicated restriction since the correction in the Schur complement starts in order two. If $P\ne0$ its rank over $k((t))$ is at least twelve. Thus the rank is at least $48$, and Lemma~\ref{lem:upper} gives equality. This finishes Theorem~\ref{th:net}. In particular $\sqrt{I_{2j}}=(P)$ for each of the six ideals of Corollary~\ref{cor:ideals}.

\section{Equations for minimal border rank}\label{sec:tensor}
Let $T:U\times V\longrightarrow W$ be bilinear, with all dimensions $n$. For arbitrary $T$ form the pairing
\[
 \mathcal D_T(u,v)=T(u_1,v_1)\wedge\cdots\wedge T(u_n,v_n).
\]
For $\lambda\vdash n$ restrict to the images of a primitive Young idempotent on $U^{\tens n}$ and its sign adjoint on $V^{\tens n}$. Write $d_\lambda(T)$ for the rank. These ranks are independent of the tableaux by Schur duality. Every entry has degree $n$ in $T$.

\begin{lemma}\label{lem:tensor}
If $\underline{\mathrm R}(T)\le n$ then $d_\lambda(T)\le f^\lambda$ for all $\lambda$.
\end{lemma}
\begin{proof}
The sum of $n$ general pure tensors is the split multiplication tensor in suitable bases. The assertion on its orbit closure follows by minors.
\end{proof}

Call $T$ binding if, after permuting modes, there exist $u_0,v_0$ such that $R=T(-,v_0)$ and $L=T(u_0,-)$ are invertible. This is the two-slice hypothesis in the classification problem discussed in \cite{JLP}. Write $M_u=T(u,-)L^{-1}$.

\begin{theorem}\label{th:tensor}
On the binding locus in format eight, the equations
\[
 [M_u,M_{u'}]=0\quad(u,u'\in U),\qquad d_{(3,3,2)}(T)\le42
\]
cut out the tensors of border rank eight set-theoretically. The second condition consists of the size $43$ minors of one Schur projection of $\mathcal D_T$. For binding tensors of smaller format the commutation equations suffice.
\end{theorem}
\begin{proof}
Define a law on $W$ by $(Ru)(Lv)=T(u,v)$. It has unit $T(u_0,v_0)$ and the $M_u$ are all its left multiplications. If these commute then $ab=ba$ by applying them to the unit. Moreover $(ab)c=c(ab)=a(cb)=a(bc)$. Conversely a commutative associative law satisfies the equations of commutation. On the open set of the two invertible slices the law varies regularly. It is split for a general sum of $n$ pure tensors, so border rank $n$ implies smoothability. A smoothing conversely expresses the tensor as a degeneration of split multiplication after the fixed basis changes. The invertible slice gives the lower bound $n$. For a commutative associative law the projected rank is precisely $m_\lambda$ of that algebra. Apply Theorem~\ref{th:main}.
\end{proof}

The same decision works in arbitrary format if every local factor of the resulting commutative algebra has length at most eight. Apply the test separately to each length-eight factor. Products of smoothings give a smoothing, and along a smoothing over a complete discrete valuation ring the orthogonal idempotents of the special fibre lift, giving smoothings of the factors. This argument requires the two invertible slices. The equations in Lemma~\ref{lem:tensor} themselves hold on the entire secant variety.

\section{Why the tests fail in large lengths}\label{sec:large}

\begin{theorem}\label{th:large}
In every sufficiently large length there exist nonsmoothable local Gorenstein algebras $C$ for which $\G(C)$ embeds in the regular representation. Thus even the full list of multiplicity inequalities is insufficient in general.
\end{theorem}

We give uniform estimates, without optimizing their constants. For $\rho\vdash m$ let $e(\rho)=m+1-\rho_1-\rho'_1$, the number of boxes outside the first row and column.

\begin{lemma}\label{lem:small}
For every algebra $A$ of length $m$,
\[
 m_\rho(A)\le64^{e(\rho)}f^\rho .
\]
Equality with the regular multiplicity holds on hooks, and for Gorenstein $A$ also when $e(\rho)=1$.
\end{lemma}
\begin{proof}
First project to sign on $b$ slots and to invariants on the remaining slots. Empty the symmetric slots by the trace argument of Section~\ref{sec:canonical}. The opposite projector empties the complementary slots, leaving the perfect pairing $\bw^b A\times\bw^{m-b} A\to\det A$. The dimension is $\binom mb$, giving the hook assertion by Pieri.

We recall the one-mark version of \cite{AQ}. For Gorenstein $A$ pick dual bases $u_i,v_i$ for a Frobenius pairing with $u_1=1$, and set $\Delta=\sum u_i\otimes v_i$. The algebra
\[
       \bigl(\G(A)\otimes\bw^\bullet k^{m-1}\bigr)^{S_{m-1}}
\]
with one slot distinguished is a quotient of the exterior algebra over $A$ on $(A\otimes A)/A\Delta$. Indeed the first slot gives $A$, and $a\otimes b$ maps to $a$ in that slot times the sum of $b$ in each remaining slot multiplied by its exterior generator. The trace argument and alternation on the exterior slots give surjectivity. The symmetric balanced tensor $\Delta$ vanishes in every pair of slots by the two-label calculation. The generating module is free of rank $m-1$ over $A$, since the coefficient of $v_1$ is $1$. In exterior degree $m-1$ both dimensions are $m$ by the hook calculation and branching. Every nonzero homogeneous ideal in the source meets the top degree by wedging with a complementary basis product. Thus the quotient is an isomorphism. Pieri gives regular multiplicities on the hooks of the restriction to $S_{m-1}$. Each such hook has at most one extension by a box off the first row and column. Subtracting the hook extensions proves the assertion for $e=1$.

Now write the outer hook of $\rho$ as $(a+1,1^b)$, with remaining shape $\delta$ of size $e>0$. By sign duality we may transpose so $b\le a$. The Littlewood--Richardson coefficient for the outer hook and $\delta$ is one since the skew shape is a translate of $\delta$. Project to invariants on $a+1$ slots, sign on $b$ slots and type $\delta$ on $e$ slots, taking the multiplicity space in the last set. Emptying the symmetric slots gives
\[
 m_\rho(A)\le\binom mb\dim\mathbb S_\delta A
 \le\binom mb f^\delta\binom{m+e-1}e .
\]
The last inequality follows by standardizing tableaux and remembering the sorted list of entries. The hook-length formula gives
\[
 f^\rho\ge 4^{-e}\binom me\binom{m-e-1}b f^\delta.
\]
Indeed the corner hook length of the outer hook does not change. Its other hook lengths grow by the row or column sizes of $\delta$. Each ratio of new to old is at most $1+j\le2^j$ for increment $j$, and the increments sum to $2e$. Finally
\[
 \frac{\binom mb}{\binom{m-e-1}b}\le2^{e+1},
 \qquad \frac{\binom{m+e-1}e}{\binom me}\le\binom{2e-1}e\le4^e .
\]
The first inequality follows by increasing the upper argument one at a time, the second by monotonicity in $m$. This proves the estimate.
\end{proof}

\begin{proposition}\label{pr:product}
Let $A$ be Gorenstein of length $m$, let $N=m+L\ge 2\cdot256^2 m$, and put
\[
 B=k\oplus k^{L-2}\oplus k\omega,\qquad
 xy=q(x,y)\omega,\qquad \omega\,\mathfrak m_B=0
\]
for a nondegenerate symmetric form $q$. Then $\G(A\times B)$ embeds in $k[S_N]$.
\end{proposition}
\begin{proof}
The determinant degree of $B$ is $L$. For a shape $\beta$ to survive, the minimum degrees on the two sides force
$(L-\beta_1)+(L-\beta'_1)\le L$, so $e(\beta)\le1$. Lemma~\ref{lem:small} gives regular multiplicities there. The orthogonal idempotents of a product give
\[
 \G(A\times B)\cong
 \operatorname{Ind}_{S_m\times S_L}^{S_N}\G(A)\boxtimes\G(B).
\]
Indeed the determinant splits according to the $m$ positions assigned to $A$, and different assignments pair to zero.

For $\lambda\vdash N$ put $e=e(\lambda)\ge2$, the smaller cases already following from the lemma. In the Littlewood--Richardson sum both input shapes are contained in $\lambda$. Thus the ratio to $f^\lambda$ is at most $64^e$ times the probability that the first $L$ entries of a uniform standard tableau of shape $\lambda$ contain at most one interior box. This follows by branching, since the sum of $f^\alpha c_{\alpha,\beta}^\lambda$ over $\alpha\vdash m$ is the number of standard skew tableaux of $\lambda/\beta$.

For an upper bound record a standard order on the outer hook, one on the interior, and a choice of $e$ interior positions among $N$. The hook-length bound in the preceding proof shows that at least a fraction $4^{-e}$ of these choices give a tableau. In an unrestricted choice the chance that at least $e-1$ of the $e$ positions are among the last $m$ is at most $e(m/N)^{e-1}$ by the union bound for sampling without replacement. Consequently
\[
 \frac{m_\lambda(A\times B)}{f^\lambda}
 \le e\,256^e(m/N)^{e-1}\le1 .
\]
The final bound holds at $e=2$ and decreases thereafter.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:large}]
First we specialize the product while retaining the Gorenstein property. Take a local Gorenstein algebra $A$ of length $m>1$, residue map $\epsilon$ and socle generator $\sigma$. Let $\lambda$ be a Frobenius functional of $B$. On the vector space $A\oplus B$ keep multiplication on $A$, make $a$ act on the second summand by $\epsilon(a)$ and put
\[
                   u*v=t\,uv+\lambda(uv)\sigma,\qquad u,v\in B.
\]
This is associative by the Frobenius identity, $\epsilon(\sigma)=0$ and $a\sigma=\epsilon(a)\sigma$. For $t\ne0$ the map $u\mapsto t^{-1}u+t^{-2}\lambda(u)\sigma$ embeds $B$ as a unital ideal. The complementary idempotent gives $A$ as the other factor. At zero the result is local with socle $k\sigma$ by nondegeneracy. All multiplicity bounds persist by specialization.

It remains to force nonsmoothability of the special fibre. Let $A$ have Hilbert function $(1,h,h,1)$, given by a symmetric cubic tensor $T$ on $k^h$ whose contractions span $(k^h)^*$. Explicitly its underlying space is
$k\oplus k^h\oplus(k^h)^*\oplus k\sigma$,
with $xy=T(x,y,-)$, $x\phi=\phi(x)\sigma$ and all remaining products in the maximal ideal zero. Symmetry gives associativity and the socle is $k\sigma$. Set $h=\lfloor N/(4\cdot256^2)\rfloor-1$, so $m=2h+2$ satisfies Proposition~\ref{pr:product}. On the fixed vector space of length $N$ the special laws retain all $\binom{h+2}3$ independent cubic coefficients. They form an injective affine-linear family on the open set of full contractions. The smoothable laws lie in the closure of the split orbit of dimension at most $N^2$. Since $\binom{h+2}3>N^2$ for every sufficiently large $N$, the general member is nonsmoothable.
\end{proof}

By Section~\ref{sec:tensor}, these local Gorenstein multiplication tensors pass every determinant Schur rank inequality and all commutation tests while having border rank greater than $N$. The Frobenius form makes their trilinear presentation symmetric, with an invertible slice in every mode.

\begin{corollary}\label{cor:gap}
In every sufficiently large dimension $N$, there are symmetric tensors with an invertible slice in every mode and border rank $\Theta(N^2)$ satisfying $d_\lambda\le f^\lambda$ for \emph{every} $\lambda\vdash N$. They are multiplication tensors of local Gorenstein algebras.
\end{corollary}
\begin{proof}
Use the same family. Extracting the coefficient of $\sigma$ gives a Frobenius form independent of the cubic, pairing $1$ with $\sigma$, the vector space with its dual and the new summand by its fixed form. Hence the associated symmetric tensors still have $\binom{h+2}3$ independent parameters. The variety of ordinary border rank at most $r$ has dimension at most $3Nr$ by parametrizing sums of pure tensors. Thus the general tensor has border rank at least $\binom{h+2}3/(3N)$, of order $N^2$, and the elementary slice bound is $N^2$. The inequalities follow from Theorem~\ref{th:large} and its construction.
\end{proof}

\section{Reproducing the finite identities}\label{sec:check}
Run \texttt{python check.py} inside \texttt{verification/eight} with SymPy and python-flint. The computation uses rational, integer and polynomial arithmetic. Its only auxiliary input consists of the twelve kernel vectors for Lemma~\ref{lem:upper}. The code first regenerates the $3778$ nonzero coefficients of $B$ by the row permutations and column signs in Section~\ref{sec:block}. A term contributes the sign of the permutation of the unit, single letters and products, times the sign needed to sort the three quadratic pairs. It then checks the polynomial kernel identity.

The routines \texttt{factor}, \texttt{ranks} and \texttt{multiple} implement the calculations of Sections~\ref{sec:cross}--\ref{sec:multiple}. In the rank-four calculation, with current skew pivot $b_{ab}$, the entry on the remaining indices $i,j$ becomes
\[
 (b_{ab}b_{ij}-b_{ai}b_{bj}+b_{aj}b_{bi})/p
\]
where $p$ is the preceding pivot, initially one. This is skew elimination with a common nonzero scaling. The code divides in the integer polynomial ring. It stops when every remaining entry vanishes. No assertion of a uniform rank is inferred from a finite set of numerical specializations.

\begin{question}
What is the first length $n>8$ at which the embedding $\G(A)\hookrightarrow k[S_n]$ fails to detect a nonsmoothable local algebra of length $n$?
\end{question}

\end{document}